\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\newcommand{\risk}{\mathcal R}
\title{Stable doubled interpolation of reflected Gaussian spectral bins at finite budget and noise}
\author{Lin Tao\\Independent Researcher, Shanghai, China}
\date{}
\begin{document}
\maketitle
\begin{abstract}
We study deterministic common-centre observations of exactly reflected Gaussian transition spectra on arbitrary known finite grids. With $m$ centres and joint absolute-sum directional error at most $\delta$ per centre, a fixed near-equidistant centre design gives dimension-uniform risk at most $\exp[-2m\log m+O(m)]+\delta\exp[O(m)]$. For moderate transition gaps, at most one nearly coincident shifted node is removed; for arbitrarily small positive gaps, the ill-conditioned paired separation cancels at the actual midpoint evaluation. A matching exact-data adaptive lower bound and a continuum noise obstruction give the sharp leading joint logarithmic exponent $\min(2,a)$ when $\delta=\exp(-am\log m)$, $a>0$ fixed. This is a finite reflected transition model, not a gravitational realization or a sharp subleading two-parameter risk formula.
\end{abstract}
\section{Observable model}
Gaussian weights and reflection comparisons arise in algebraic questions about area spectra and relative boosts; see Chandrasekaran~\cite{ch}. We isolate a finite mathematical observation interface, without assuming realization by a gravitational state.

Fix $S,\sigma,B>0$, $c_0=3S/4$ and a positive-gap bin $J\subset(0,S)$ containing an open interval; $\inf J$ may be zero. Let $s_i\in(0,S)$, $i=1,\ldots,N$, be distinct known sites, with no spacing floor. The unknown source is a real symmetric matrix $H$ with $\|H\|\le B$. Set $t_{ji}=|H_{ji}|^2=t_{ij}$ and
\[
 K(s,c)=e^{-s-(s-c)^2/(2\sigma^2)},\quad
 w_s(c)=\sqrt{K(s,c)},\qquad Z(c)=\sum_i K(s_i,c).
\]
Define signed directional and cross rows
\[
 R_D(c)=\sum_{s_j-s_i=D}t_{ji}K(s_i,c),\qquad
 C_D(c)=\sum_{s_j-s_i=D}t_{ji}w_{s_i}(c)w_{s_j}(c).
\]
For each chosen legal centre $c\in(0,S)$, the observation contains the complete normalized signed spectra $R_D(c)/Z(c)$ and the reflected direction $R_{-D}(c)/Z(c)$. Their combined absolute-sum error is at most $\delta$, adversarial and deterministic, separately at each centre. No boost observations are supplied. Atom locations are known from the grid; any errors at other locations may be discarded. The target is $T=\sum_{D\in J}C_D(c_0)/Z(c_0)$. Let $\risk_m(\delta)$ be the infimal worst absolute error for at most $m$ deterministic, possibly adaptive, centre queries, the supremum over grids, sources and errors, the known grid supplied before querying.
\begin{theorem}\label{main}
There are constants $C,c,\delta_0>0$, depending only on fixed model parameters and $J$, such that for $m\ge2$ and $0\le\delta\le\delta_0$,
\[
 e^{-2m\log m-Cm}\le\risk_m(\delta)
 \le e^{-2m\log m+Cm}+\delta e^{Cm},\qquad
 \risk_m(\delta)\ge c\delta.
\]
The upper holds uniformly over \emph{all} positive gaps, without a gap or site-spacing floor. In particular for every fixed $a>0$,
\[
 \lim_{m\to\infty}\frac{-\log\risk_m(e^{-am\log m})}{m\log m}
 =\min(2,a).
\]
\end{theorem}
\section{Exact normalizations and shifted arguments}
For $D>0$, completion of squares gives
\[
 K(s+D,c)=e^{-D}K(s,c-D),\quad
 w_s(c)w_{s+D}(c)=\rho_D K(s,c-D/2),\quad
 \rho_D=e^{-D/2-D^2/(8\sigma^2)}.
\]
Reflection symmetry of $t$ implies $R_{-D}(c)=e^{-D}R_D(c-D)$ and $C_D(c_0)=\rho_DR_D(z_D)$ for $z_D=c_0-D/2$. Introduce the exponential row
\[
 F_D(u)=\frac{e^{u^2/(2\sigma^2)}}N R_D(u)
 =\sum_{s_j-s_i=D}\frac{t_{ji}}N e^{-s_i-s_i^2/(2\sigma^2)}e^{s_i u/\sigma^2}.
\]
Its coefficients are nonnegative; their sum $M_D$ obeys $\sum_{D>0}M_D\le B^2$ by $\sum_{ij}|H_{ji}|^2\le NB^2$. In particular
\begin{equation}\label{deriv}
 \sup_{u\in[-S,S]}|F_D^{(n)}(u)|\le M_De^{S^2/\sigma^2}(S/\sigma^2)^n .
\end{equation}
For any legal centre $c$, the two signed rows of one measured direction supply $F_D(c)$ and $F_D(c-D)$ through multiplication by the known factors
\[
 \frac{Z(c)}N e^{c^2/(2\sigma^2)},\qquad
 \frac{Z(c)}N e^{D+(c-D)^2/(2\sigma^2)} .
\]
These are bounded uniformly, since $e^{-S-S^2/(2\sigma^2)}\le Z(c)/N\le1$ for $c\in[0,S]$. Consequently the summed error across positive gaps and both converted values per original query is $O(\delta)$. Shifted arguments are algebraically supplied data, not extra experimental centres. The target is
\begin{equation}\label{target}
 T=\frac N{Z(c_0)}\sum_{D\in J}\rho_De^{-z_D^2/(2\sigma^2)}F_D(z_D).
\end{equation}
\section{A stable doubled node design}
\begin{lemma}\label{stable}
For each $m\ge2$ a fixed legal menu $c_i$, $i=0,\ldots,m-1$, containing $c_0$, allows selection from $\{c_i\}\cup\{c_i-D\}$ of $n_D\in\{2m-1,2m\}$ distinct nodes with cardinal polynomials $\ell_{u,D}$ satisfying
\[
 \sup_{0<D<S}\ \max_{u\in U_D}|\ell_{u,D}(z_D)|\le e^{Cm}.
\]
\end{lemma}
\begin{proof}
Write $h=S/(8m)$. One explicit menu is
\[
 c_i=c_0-hi-\frac{S i^2}{64 m^3}.
\]
Its single-list spacing is at least $h$. For $j=i+d$, the difference is
\[c_i-c_j=hd+\frac{S d(i+j)}{64m^3}.\] Distinct displacements differ by at least $3h/4$, because the correction is between zero and $h/4$; equal displacements have separation at least $S/(32m^3)$. Thus every positive difference is distinct with spacing $\gtrsim m^{-3}$.

A second explicit menu improves this spacing to order $m^{-2}$. Choose a prime $m<p<2m$ (Bertrand's postulate), put $b_i=i^2\bmod p\in\{0,\ldots,p-1\}$ and choose
\begin{equation}\label{modmenu}
 c_i=c_0-h\left(i+\frac{b_i}{4p}\right).
\end{equation}
All centres are legal and $b_0=0$. Single-list spacing is at least $g=3h/4$. With the same displacement $d$, the difference corrections $b_{i+d}-b_i\equiv 2di+d^2\pmod p$ are distinct since $2d$ is invertible. Thus differences are separated by at least $h/(4p)$; distinct displacements differ by at least $h/2$. Use the modular menu and set $r=h/(16p)$ (or $r=S/(128m^3)$ for the first menu).

If $D\ge r$, a cross-list distance less than $r$ requires a positive centre difference within $r$ of $D$; diagonal and wrong-sign pairs cannot qualify. Positive differences are separated by at least $4r$, so there is at most one such pair. Delete its shifted node, if present, including an exact coincidence. All remaining cross-list separations are at least $r$, and $n_D=2m$ or $2m-1$.
If $0<D<r$, retain both lists. At each node the nearest other node is its partner at distance $D$, because nonpaired cross separations are at least $g-D>D$.

For any retained $u$, order distances to the other $n_D-1$ nodes as $d_1\le\cdots\le d_{n_D-1}$. Each list has spacing at least $g$, so an interval of radius $t$ contains at most $2+4t/g$ points from the union. Counting $u$ gives $d_l\ge g(l-1)/4$ for $l\ge2$. It follows that
\begin{equation}\label{denom}
 \prod_{v\ne u}|u-v|
 \ge d_1(g/4)^{n_D-2}(n_D-2)!\ge d_1 e^{-Cm}.
\end{equation}
Here $g\asymp m^{-1}$ and $n_D=2m+O(1)$, so the last inequality follows from $n!\ge(n/e)^n$. For $D\ge r$, $d_1\ge r$ and its polynomial loss is absorbed in $e^{Cm}$. With nodes and target in $[-S,S]$, the numerator of $\ell_{u,D}(z_D)$ is at most $\max(1,2S)^{n_D-1}$.

When $0<D<r$, however, the nearest denominator $d_1=D$ can be arbitrarily small. This is resolved by the actual target: $z_D$ is the midpoint of the retained pair $c_0,c_0-D$. For every selected node $u$, at least one of those endpoints differs from $u$ and contributes a factor $D/2$ to its cardinal numerator. Hence
\[
 |\ell_{u,D}(z_D)|\le
 \frac{(D/2)\max(1,2S)^{n_D-2}}{De^{-Cm}}
 \le e^{C'm}.
\]
This is an evaluation bound, not a uniform cardinal supremum at arbitrary arguments. If $z_D$ coincides with a retained node the cardinals take their exact nodal values. All cases prove the lemma.
\end{proof}
\section{Upper bound with true joint noise}
Use the interpolant of the retained noisy values of $F_D$ evaluated at $z_D$, then assemble \eqref{target}. The real noiseless interpolation remainder, including extrapolation within $[-S,S]$, is bounded by
\[
 |F_D(z_D)-P_D(z_D)|\le
 \frac{\sup|F_D^{(n_D)}|}{n_D!}\prod_{v\in U_D}|z_D-v|
 \le C M_D\frac{C_1^{n_D}}{n_D!}.
\]
Indeed, subtract a multiple of the node polynomial to make an additional zero at the target and apply Rolle's theorem; if it is a node the error is zero. Summation using \eqref{deriv} and $n_D\ge2m-1$ bounds total bias by $e^{-2m\log m+Cm}$.

Let $\epsilon_{i,D}^{+},\epsilon_{i,D}^{-}$ be the errors in the two converted rows supplied by query $i$. Each query has $\sum_D(|\epsilon_{i,D}^{+}|+|\epsilon_{i,D}^{-}|)\le C\delta$. Lemma~\ref{stable} then gives
\[
 \sum_{D\in J}|\widetilde P_D(z_D)-P_D(z_D)|
 \le e^{Cm}\sum_i\sum_D
 (|\epsilon_{i,D}^{+}|+|\epsilon_{i,D}^{-}|)
 \le\delta e^{C'm}.
\]
Dropped nodes have zero weight. This bound does not multiply by the number of gaps and allows a different evaluation argument for every gap. Since the multipliers in \eqref{target} are uniformly bounded, it proves the upper part of Theorem~\ref{main}.
\section{Exact adaptive lower bound on a pre-disclosed grid}
Choose a compact positive-width interval $[D_-,D_+]$ inside $J$. Fix $K=4m$ equally spaced distinct gaps $D_j$ in that interval before queries. For each gap pre-place $2m+1$ edges with starts $s_{jl}=a_j+l\eta$, $0\le l\le2m$, $\eta=\eta_0/m$ with $2\eta_0<\min(D_-,S-D_+)$. Endpoints $s_{jl}+D_j$ are in $(0,S)$; successive bases $a_j$ avoiding finitely many existing vertices make all edges disjoint. The complete known grid has $N=2K(2m+1)=O(m^2)$ sites. Let the baseline have squared entries $B^2/2$ on these edges, zero elsewhere, and run the deterministic algorithm on its exact data. Pad the realised query list to $m$ if needed (it cannot change the already realised transcript).

For a prospective gap $D$, the product
\[
 \prod_i|z_D-c_i|\,|z_D-(c_i-D)|
\]
has, as affine functions of $D$, roots $\pm2(c_0-c_i)$, each factor scaled by $1/2$. Delete one nearest gap lattice site per root, at most $2m$ sites. For any root, if lattice spacing is $\Delta$, its $l$-th nearest distance is at least $(l-1)\Delta/2$ for $l\ge2$. Thus its summed truncated negative logarithms over survivors are bounded by
\[
 \sum_{l=1}^{K-1}\log_+(2/(l\Delta))=O(K)
\]
by the factorial bound and $\Delta\asymp1/K$. Averaging the sum over all $2m$ roots across at least $K/2$ survivors selects a gap $D$ with product at least $e^{-Cm}$. This avoids multiplying individually worst small separations.

On the already present edge group at that gap, form
\[
 P(X)=\prod_{i=1}^m
 (X-e^{\eta c_i/\sigma^2})(X-e^{\eta(c_i-D)/\sigma^2})
 =\sum_{l=0}^{2m}b_l X^l .
\]
Its coefficient absolute sum is at most $e^{Cm}$ since roots are uniformly bounded. Set $v_l=b_l e^{s_l+s_l^2/(2\sigma^2)}$ on that group. Their exact perturbation row is
\[
 E(u)=\sum_l v_l K(s_l,u)
 =e^{-u^2/(2\sigma^2)+a_j u/\sigma^2}P(e^{\eta u/\sigma^2}).
\]
It vanishes at both argument lists. The uniform lower mean-value bound $|e^{\eta u/\sigma^2}-e^{\eta v/\sigma^2}|\ge c\eta|u-v|$ on $[-S,S]$ and pooled product yield $|E(z_D)|\ge e^{-2m\log m-Cm}$.

Set $U=\max_l|v_l|>0$, $U\le e^{Cm}$, and perturb only this group by squares $q_l^\pm=B^2/2\pm B^2 v_l/(4U)$. All squares are in $[B^2/4,3B^2/4]$. Actual symmetric matrices with entries $\sqrt{q_l^\pm}$ on disjoint edges have norm $<B$. All signed rows at realised queries are exactly identical to the baseline, since the perturbation row vanishes at both lists; all other gaps unchanged and normalization common. By induction both worlds give the same adaptive transcript and output. Their normalized target separation, $2(B^2/(4U))\rho_D|E(z_D)|/Z(c_0)$, is at least $e^{-2m\log m-O(m)}$ because $Z(c_0)\le N=O(m^2)$. Half separation is a minimax lower bound. This uses a grid chosen before the adaptive policy, and zero measurement error is admissible for any $\delta$.
\section{Noise obstruction and joint exponent}
Fix one legal edge with gap inside $J$ and two distinct known sites. Compare squared amplitudes $B^2/2\pm c_1\delta$ with $c_1>0$ sufficiently small, so both worlds meet the norm cap. Their combined normalized signed records have difference at most $2\delta$ at every legal centre, because every raw weight and reciprocal normalization is bounded for the fixed grid. The midpoint of the two records is admissible simultaneously for either source, even on the complete continuum. Their target separation is a fixed positive multiple of $\delta$. Thus $\risk_m(\delta)\ge c\delta$. For $\delta=e^{-am\log m}$ the two lower bounds and established upper squeeze the leading negative logarithm to $\min(2,a)m\log m+O(m)$, proving Theorem~\ref{main}.

The theorem relates exact-data query cost to deterministic measurement precision. It does not determine sharp subleading factors or a complete joint minimax law (in particular, it does not establish that exponential amplification is necessary). The upper construction extends wherever exact reflected positive transition squares have the same aggregate coefficient bound. Our lower is for unknown scalar sources on a known grid, not a uniquely calibrated source sector, arbitrary randomized design, finite arithmetic roundoff, approximate reflection, or a gravitational gluing or detector claim.

\section*{Use of AI}
This work was developed under the author's direction with extensive assistance from generative AI in mathematical research and manuscript preparation. The AI assistant contributed to the mathematical arguments and drafted most of the manuscript.
\section*{Reproducibility}
The original research archive retained by the author preserves the two research records and exact rational diagnostics for both centre menus, including almost coincident shifted pairs with separation $10^{-80}$ and $10^{-100}$, as well as original predecessor diagnostics. The uniform estimates are proved above, not inferred from these finite tests.


\begin{thebibliography}{9}
\bibitem{ch} V. Chandrasekaran, \emph{An algebraic quantization of gravity from the null cone}, \href{https://arxiv.org/abs/2611.34924v5}{arXiv:2611.34924v5}, especially (5.38), Apps. E and Sec. 7.1.
\end{thebibliography}
\end{document}